\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={A Short Proof of Mnëv's Universal Partition Theorem}}
\newtheorem{theorem}{Theorem}
\begin{document}
\title[Mnëv's universal partition theorem]{A Short Proof of Mnëv's Universal Partition Theorem}
\author{Luca Blanchi}
\date{December 24, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
We give a short proof of Mnëv's universal partition theorem in the formulation of Richter-Gebert. We identify a gap in his proof by exhibiting three points in his construction that become collinear while all polynomial signs remain fixed. Our construction avoids this obstruction by leaving one endpoint of each comparison segment unlabeled. For any finite family of integer polynomials, we assign to each polynomial a single triple of planar points whose orientation gives its sign. The triples are pairwise disjoint, all other orientations are fixed, and the points remain distinct even at zeros. A single Nash embedding identifies the normalized realization spaces with the corresponding sign conditions times a common Euclidean space.
\end{abstract}
\maketitle

\section{The partition theorem}

Mnëv's universality theorem \cite{M88} concerns a single primary basic semialgebraic set. His partition theorem \cite{M91} asks for a common construction for all sign conditions of a polynomial system. The same change of coordinates must work on both sides of each zero set and on the zero set itself.

For a rank-three chirotope $\chi$ on a finite label set $E$, write $\mathcal R(\chi,\mathcal B)$ for the space of labeled planar configurations with these orientation signs, normalized by placing a positive basis $\mathcal B$ at $(0,0),(1,0),(0,1)$, respectively. We fix the overall sign by this convention.

\begin{theorem}\label{thm:partition}
Let $f_1,\ldots,f_m\in\mathbb Z[x_1,\ldots,x_n]$ and put
\[
 X_\sigma=\{x\in\mathbb R^n:\operatorname{sgn} f_i(x)=\sigma_i
 \text{ for all }i\},\qquad \sigma\in\{-1,0,1\}^m.
\]
There are simple acyclic rank-three chirotopes $\chi_\sigma$ on a common set $E$ with a common positive basis $\mathcal B$ and pairwise disjoint ordered triples $T_1,\ldots,T_m$ such that
\[
 \chi_\sigma(T_i)=\sigma_i.
\]
Up to permutation, every other triple has a fixed sign. The families $(X_\sigma)_\sigma$ and $(\mathcal R(\chi_\sigma,\mathcal B))_\sigma$ are stably equivalent. Moreover, for some $N$ there is a Nash embedding
\[
 \Phi:\mathbb R^n\times\mathbb R^N\longrightarrow (\mathbb R^2)^E,
 \qquad \Phi(X_\sigma\times\mathbb R^N)=\mathcal R(\chi_\sigma,\mathcal B)
\]
for every $\sigma$, with rational inverse on its image.
\end{theorem}

Here Nash means real analytic and semialgebraic. The embedding is defined on the whole product, even when individual sign conditions are singular. An impossible sign vector gives a nonrealizable oriented matroid.

The stable equivalence is that of Richter-Gebert \cite[Theorem 2.5]{RG}. It is generated by rational homeomorphisms of the unions, rational in both directions, and projections, each map taking every member onto its counterpart. The fibres of a stable projection are given by a common system of linear equations and strict inequalities in the forgotten variables with polynomial coefficients in the retained coordinates. We work over $\mathbb Q$. For the homogeneous convention of \cite{RG}, adjoin a free $s>0$, set $w=sy$ and project out $(w,s)$. An affine expression $Ay+b$ becomes $Aw+bs$.

Günzel \cite[pp.~123--124, 144--145]{G} obtained a simultaneous smooth embedding with an auxiliary manifold whose topology his proof leaves undetermined. In his unnormalized spaces, allowing both orientations of the basis, our factor is $\operatorname{Aff}(2,\mathbb R)\times\mathbb R^N$, by the unique affine change of frame. We do not address the additional adjacency requirement for uniform strata in \cite[\S9]{M91}.

We retain Richter-Gebert's arithmetic blocks and four-point configurations. The main issue is to keep every unintended orientation fixed as the inputs vary.

\section{An extra collinearity}

In the example of \cite[Figures 3 and 5]{RG}, also given in \cite[Figures 11.3.2 and 11.7.2]{Book}, the polynomial is $x_1+1-x_2$. Write $g=x_1+1$ and $h=x_2>g$. The addition block $(-1,0,x_1,g)$ ends where the comparison block $(-g,0,h)$ begins. In the numbering of Figure 3, with $X=y_{15}$, this gives
\[
 y_{14}=X-1,\qquad y_{16}=X+g,\qquad y_{17}=X+g+h.
\]
The assertion on p.~14 of \cite{RG} is that only the orientation of $(\infty,C,D)$ can vary in this comparison. Consider instead $(y_{14},C,D)$.

Choose a projective chart in which the marked point $\infty$ is at infinity and translate the origin on the base line to $y_{16}$. The two anchors now lie on a parallel line. By an affine change fixing the base pointwise we may place them at $(0,1)$ and $(s,1)$ with $s\ne0$. In Figure 5 the lines from the first anchor to $0,h$ meet those from the second to $-g,0$, respectively, at $C,D$. In homogeneous coordinates these intersections are
\[
 C=(0,g,g+s),\qquad D=(hs,h,h+s).
\]
Thus $CD$ meets the base at $-gh/(h-g)$, or in the original coordinates at
\[
 X-\frac{g^2}{h-g}.
\]
In particular, the determinant of $(y_{14},C,D)$ in these representatives is $s(h-g-g^2)$. At $(x_1,x_2)=(2,19),(3,20),(4,21)$ it is respectively $7s,0,-9s$. Even the original input $x_1-x_2$ of \cite[Lemma 3.2]{RG} stays fixed. The middle collinearity is independent of the anchors and survives every projective change of coordinates.

Our comparison uses a line whose intersection with the base stays inside a single block. Only one marked point lies inside that block.

\section{Arithmetic on the base line}

Replace $x_i$ by $p_i-q_i$ with $p_i,q_i>1$. In coordinates $(x,q)$ this adds the inequalities $q_i>1$ and $q_i>1-x_i$, with section $q_i=2+x_i^2$. Represent each quantity by a pair $(a,b)$ of values greater than one, with value $a-b$. Start with $(p_i,q_i)$ and $(3,2)$ for the variables and the constant one. Use $(2,2)$ for zero. Add componentwise, negate by interchanging entries and multiply by
\[
 (a,b)(c,d)=(ac+bd,ad+bc).
\]
Thus, as in the reduction to positive arithmetic in \cite{Shor}, we obtain by additions and multiplications pairs $(F_i,G_i)$ with $F_i-G_i=f_i(p-q)$. Compute $F_i+G_i$ as well. Form $2,3$ by addition from the unit and omit products by one. Adjoining the graph of the calculation is a rational equivalence.

On the base line we use two relations on intervals with $x<y$, $u<v$ and $x<u$,
\begin{equation}\label{eq:copy}
 y-x=v-u,
\end{equation}
\begin{equation}\label{eq:ratio}
 (v-u)(t-x)=(y-x)(t-u),\qquad t<x.
\end{equation}
Begin with an interval $[0,\lambda]$, $\lambda>0$. Multiply the local coordinates of each successive block by $\lambda$ and translate its first label to the last label of the preceding block, identifying the two labels.

For each input component and each gate output $s>1$ use a separate block, even when values agree numerically. Its local coordinates are
\[
 0,\quad 1/s,\quad 1,\quad s.
\]
Copy the unit length by \eqref{eq:copy}. Impose \eqref{eq:ratio} on $(1/s,1)$ and $(1,s)$ with $t=0$ in local coordinates. Indeed, if the second position is $r$, this gives $(s-1)r=1-r$. Hence both $s$ and $1/s$ are available as distances from the left endpoint. We copy distances between blocks by \eqref{eq:copy}, putting the earlier interval first.

For $x+y=z$ use $(0,y,z)$ and copy the lengths $y,x,z$ of the two successive intervals and their union. For $xy=z$ use
\[
 0,\quad 1/x,\quad 1,\quad y,\quad z.
\]
Copy all four positive coordinates and impose \eqref{eq:ratio} on $(1/x,1)$ and $(y,z)$ with $t=0$. This gives $(z-y)/x=(1-1/x)y$.

For each comparison append a block with just three marked positions
\[
 u,\qquad r=u+\lambda F_i,\qquad w=u+\lambda(F_i+G_i).
\]
Copy the two distances from $u$. Reserve an earlier interval $[x,y]$ of length $\lambda G_i$ in the value block for $G_i$. Define
\[
 v=u+(y-x)=u+\lambda G_i.
\]
Give $v$ no separate label. Both $r$ and $v$ lie strictly between $u$ and $w$, and $r-v=\lambda f_i(p-q)$. The position $r$ occurs in no further arithmetic operation.

The marked coordinates have a fixed strict order. They determine the calculation by subtracting the left endpoint of each value block and dividing by $\lambda$. Conversely, the calculation and $\lambda$ determine all marked coordinates rationally.

\section{Orientations and stable projections}

Use barycentric coordinates on $X+Y+Z=1$, with basis
$U=(1,0,0)$, $V=(0,1,0)$, $I=(0,0,1)$, and affine coordinates $(Y,Z)$. We write homogeneous representatives up to positive scaling and use brackets for column determinants. Put $P_t=(1,0,t)$ on $\ell=UI$, so $P_0=U$. All points off $\ell$ will have second coordinate one in their chosen representatives.

\subsection{Four points for an equality}
For either relation put $g=y-x$, $h=v-u$. On $\ell'=VI$ take $A=V+aI$, $B=A-\delta I$, where $0<\delta<a$. Set
\[
 C=A+\frac{\delta}{g}P_x,\qquad D=A+\frac{\delta}{h}P_u.
\]
These are forced by $C=AP_x\cap BP_y$ and $D=AP_u\cap BP_v$. Since
\[
 [C,D,I]=\delta(1/g-1/h),\qquad
 [C,D,P_t]=\delta\left(\frac{t-x}{g}-\frac{t-u}{h}\right),
\]
we impose collinearity with $I$ for \eqref{eq:copy} and with $P_t$ for \eqref{eq:ratio}.

Write the four points as $A+\delta d_j$. Then
\[
 d_A=0,\quad d_B=-I,\quad d_C=P_x/g,\quad d_D=P_u/h,
 \]
and hence
\[
 d_C-d_B=P_y/g,\qquad d_D-d_B=P_v/h.
\]
The remaining difference $d_D-d_C$ is $(u-x)I/g$ for \eqref{eq:copy} and $(1/h-1/g)P_t$ for \eqref{eq:ratio}. In the latter case $h/g=(u-t)/(x-t)>1$. Thus each difference is a nonzero multiple of a base point with known multiplier sign.

\subsection{One triple for a comparison}
For the unmarked endpoint $v$ use the copy construction with $h=g=y-x$, but prescribe
\[
 C=AP_x\cap BP_y,\qquad D=AP_u\cap CI.
\]
Indeed, $CI$ fixes the first coordinate of $D$ at $\delta/g$ in the chart $Y=1$. Hence $D-B=\delta P_v/g$ without requiring a separate label at $P_v$. For $S=P_r$ the ordered triple $T_i=(S,D,B)$ satisfies
\[
 [S,D,B]=\frac{\delta}{g}(r-v)=\frac{\delta\lambda}{g}f_i(p-q).
\]
The triples are disjoint since every block has its own interior label and its own comparison quadruple.

\subsection{Choosing the orientations}
Insert the quadruples one at a time, starting with $V$ and the base line. Two kinds of signs are automatic. A triple with at least two base points is determined by the order on $\ell$. For one base point and two members of a single quadruple, subtract the two corresponding columns and use the direction just computed. Only the direction $P_v$ of a comparison can pass a marked point, and the only such point is $S$. None of these signs restricts $a,\delta$. We show inductively that all other signs can be fixed across the family, keeping the points off $\ell$ distinct.

First choose $a>0$. For distinct old labels $E,F$ prescribe the sign of
\[
 [E,F,A]=[E,F,V]+a[E,F,I]
\]
by the first nonzero coefficient in increasing degree, taking zero if both vanish. Unless both labels lie on $\ell$, the coefficient signs are fixed by induction. Indeed, an automatic sign involving $I$ and two points of a quadruple only compares a direction with $I$. If both coefficients vanish in the nonautomatic case, the two distinct points $E,F$ span $\ell'$. These conditions hold for all sufficiently small $a>0$ for the given old configuration.

Fix any admissible $a$. Apply the same rule in $\delta$. With one new point the determinant is
\[
 [E,F,A]+\delta[E,F,d_i].
\]
Outside the automatic case, a zero constant term puts $E,F$ on $\ell'$. Then the second coefficient vanishes for $d_i=0,-I$ and otherwise is a positive multiple of $[E,F,U]$.

With two new points the expansion is
\[
 [E,A+\delta d_i,A+\delta d_j]
 =\delta[E,A,d_j-d_i]+\delta^2[E,d_i,d_j].
\]
For $E$ off $\ell$ the linear coefficient has fixed sign by the choice of $A$ whenever the direction is marked. For the unmarked direction let $L$ be the last finite base coordinate. If $E=V$, then $[E,A,P_j]=a$. Otherwise
\[
 [E,V,P_j]<0\quad(j=0,L)
\]
because at the insertion of $E$ the constant term in its separation parameter was $-a_E$, where $a_E$ was its anchor parameter. The choice of $A$ preserves both strict signs in $[E,A,P_j]$. Affinity in $j$ gives the same sign at $v$.

The quadratic coefficient compares two of $0,-I,P_x/g,P_u/h$ and has fixed sign since $x<u$. With three new points the determinant reduces to
\[
 \delta^2[A,d_j-d_i,d_k-d_i].
\]
Indeed the directions lie in a two-dimensional vector space. The sign follows from the order of the two directions out of $i$, since even the unmarked $v$ has fixed order relative to $x,y,u$ and $I$.

All prescriptions hold for sufficiently small $\delta>0$. Such a choice gives distinct points off $\ell$, since the differences are nonzero and $A$ is distinct from the old points. Distinctness persists for every admissible choice, as each distinct pair has nonzero determinant with some basis point. This completes the induction. The bounds on each new parameter may depend on all preceding choices.

\section{The sign tables and their realization spaces}

\subsection{Impossible sign conditions}
For every $\sigma$, keep the fixed signs just constructed and assign $\sigma_i$ to $T_i$, extending by alternation. We check the chirotope axioms even when no input has these signs. In rank three it suffices to realize the signs on each set of at most six labels, since the basis exchange axiom for chirotopes involves two triples \cite[Chapter~3]{OM}.

Start with any actual calculation. In a restriction to six or fewer labels, retain $V$ and the base points as references. Repeat the insertions with successively small parameters, keeping only selected members of each quadruple. We need only modify comparisons whose entire triple $S,D,B$ is selected.

If $C$ is absent, choose $v'$ in $(u,w)$ with $\operatorname{sgn}(r-v')=\sigma_i$ and put
\[
 D'=A+\frac{\delta}{v'-u}P_u=B+\frac{\delta}{v'-u}P_{v'}.
\]
If $C$ is present but $A$ is absent, use instead
\[
 D'=B+\frac{\delta}{g}P_{v'},\qquad D'-C=\frac{\delta}{g}(v'-y)I.
\]
Here $v'>u\ge y$. In both cases the retained directions other than $BD'$ are unchanged up to positive factors. In the one-point expansion the first coordinate of $(D'-A)/\delta$ is still positive, which is all that matters when the constant term vanishes. For two points the direction $BD'$ is covered by the same endpoint argument as before. In the second case the quadratic term for $C,D'$ keeps its sign because $v'-g>x$. The internal triangles $ABD'$ or $BCD'$ keep their signs as well, by $u<v'$ or $y<v'$.

If both $A$ and $C$ are present, five labels are already used. Move $r$ within $(u,w)$ to the desired side of $v$, or to $v$ itself. At most one other label is present, so no pair from the quadruple copying $F_i$ can constrain $S$. The only direction in the selected quadruple inside this block is $BD$. Finally, two selected comparison triples exhaust six labels and the first case applies to both. This proves local realizability.

Every pair extends to a basis using one of $U,V,I$, since none of the changed triples involves these labels. Thus the matroid is simple. It is acyclic since each circuit has at most four elements and its signs can be read in a planar restriction by extending a maximal independent subset of the circuit to a basis.

\subsection{Recovering the parameters}
In any realization normalized at $\mathcal B=(U,V,I)$, determinants with two basis points give the prescribed barycentric signs. Normalize finite base points by their first coordinate and points off $\ell$ by their second. This recovers the ordered base coordinates and the parameters $a,\delta$ from $A,B$, with $0<\delta<a$ by the signs with $U,V$. The incidences force $C,D$ and both arithmetic relations. In each comparison $CI$ forces $D$, so the sign of $T_i$ recovers the sign of $f_i$. In particular an impossible sign table has no realization.

Conversely, an input and any admissible sequence of parameters give a realization. All formulas in both directions are rational on the respective unions. No denominator vanishes when $r=v$.

\subsection{The common Euclidean factor}
After division by the displayed powers of $\delta$, each nonautomatic sign condition is affine in the parameter being chosen. For $z=a$ or $\delta$, discard identities and conditions with zero constant term that hold for all $z>0$. The discarded indices are fixed throughout the family. Besides $z>0$ the remaining inequalities have the form $\alpha_j+\beta_jz>0$ with $\alpha_j>0$, including $a-\delta>0$ at the second step. Their coefficients are rational in the preceding coordinates with positive denominators. Clearing these gives stable projections with common rational sections
\[
 z=\frac{1}{1+\sum_j(\beta_j/\alpha_j)^2},
\]
since $1+t^2>|t|$. Together with the sections for $q_i$ and $\lambda$ this gives fibrewise deformation retractions by straight-line interpolation \cite[p.~6]{ZAK} and proves stable equivalence.

To trivialize each open interval fibre, use its full list of strict inequalities $\ell_j(z)=\alpha_j+\beta_jz>0$, including positivity when imposed. Put
\[
 T(z)=z-\sum_j\frac{\beta_j}{\ell_j(z)},\qquad
 T'(z)=1+\sum_j\frac{\beta_j^2}{\ell_j(z)^2}>0.
\]
Each active term $-\beta_j/\ell_j(z)$ tends to $-\infty$ at a finite left endpoint or $+\infty$ at a finite right endpoint. At an infinite endpoint the linear term dominates. Thus $T$ maps the interval bijectively onto $\mathbb R$. Its inverse is analytic in the new coordinate and all preceding parameters by the implicit function theorem, and semialgebraic by its graph.

Apply this change successively to the $q_i$, to $\lambda$ and to each pair $a,\delta$. For $k$ quadruples this gives the asserted map with $N=n+1+2k$. Its inverse on the image recovers the parameters and evaluates the rational functions $T$. These formulas extend to an open neighborhood of the image, so the map is an immersion as well as a homeomorphism onto its image. This proves Theorem~\ref{thm:partition}.\qed

\subsection{Computing the chirotope}
This gives a circuit version of the polynomial-time construction envisaged in \cite[\S7]{G}. Let $L$ be the description length of a division-free integer circuit with binary gates, including the input and output lists. Build constants by binary doubling and addition, and reuse each output wherever needed. The pair calculation has constant cost per gate, giving $O(L)$ labels in all. The orientation rules use the order of the labels, the prescribed comparison signs and previously computed signs. In particular, when a leading coefficient vanishes the next sign is determined by the direction formulas, without evaluating the circuit. Given $\sigma$, processing triples in insertion order takes $O(L^3)$ table operations on signs and indices of $O(\log(L+2))$ bits.

\end{document}